\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,amsmath,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\CC}{\mathbb C}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Aff}{\mathcal U}
\newcommand{\St}{\operatorname{Stab}}

\newcommand{\F}{\mathbb F}

\newcommand{\radam}{\operatorname{Rad}_{\mathrm{am}}}

\newcommand{\HStr}{\operatorname{HS}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\eps}{\varepsilon}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title[Positive deficiency and confinement]{Finite normal subgroups, positive deficiency, and confinement}
\author{Hyun Tark}
\date{}
\ifdefined\pdfmapfile
\pdfmapfile{+cm.map}
\pdfmapfile{+cmextra.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+latxfont.map}
\pdfmapfile{+euler.map}
\fi
\begin{document}
\begin{abstract}
We prove that a finitely presented group of positive deficiency has no nontrivial finite normal subgroup, answering the discrete-group question of Hillman and Schmidt. The proof is a complementary trace formula for integral partial projective resolutions: the signed Euler trace $\kappa$ determines the projected top-kernel dimension as $\kappa(1-|N|^{-1})$ for a nontrivial finite normal subgroup $N$, with a strict unit gap in even degree. We exhibit sharp examples with a nonfree integral Euler class. Applications concern the centre conjecture of Murasugi, abstract commensurators, and simplicity and unique trace of intermediate reduced group $C^*$-algebras.

Independently, for a countable group $G$ with $b_1^{(2)}(G)>0$, an infinite normal subgroup $K$, and a subgroup $H$ with finite $b_1^{(2)}(H)$, we characterize confinement of $H$ by $K$: it occurs exactly at finite index or when $H$ meets the amenable radical nontrivially. The proof gives a uniform finite set of conjugators avoiding prescribed finite sets and infinite stabilizer intersections, without assuming separability. The central techniques are independent sampling of an intersection graph and an injective restriction map in cohomology with affiliated-operator coefficients.
\end{abstract}
\maketitle
\section{Introduction}
The deficiency of a finitely presented group is the maximum of the number of generators minus the number of relators over its finite presentations. A finite presentation with more generators than relators is a strong condition, but the resulting group need not be torsion-free or residually finite. This raises a more focused question: can such a group possess a nontrivial finite \emph{normal} subgroup? Hillman and Schmidt proved an obstruction in the pro-$p$ setting and asked about the corresponding discrete statement \cite{HillmanSchmidt}. Hillman formulated the discrete question again after Theorem 14 of \cite{HillmanComm}. Our first result answers this question: positive deficiency rules out a nontrivial finite normal subgroup.

The paper also studies a distinct problem concerning intersections of conjugates in groups of positive first $L^2$-Betti number. Conjugate avoidance asks for a conjugator that puts a subgroup far from previous conjugates and simultaneously avoids a prescribed finite set of group elements. A subgroup $H$ is confined by $K$ if a finite set of nonidentity elements meets every $kHk^{-1}$, $k\in K$. We show that, under exact hypotheses, a finite list of conjugators can be chosen uniformly in advance.

\subsection*{Main results and scope}
Write $\beta(G)=b_1^{(2)}(G)$ and $R=\radam(G)$. Our two principal contributions and their applications are as follows.
\begin{enumerate}
\item \textbf{A trace gap for integral projective resolutions.}
Given a nontrivial finite normal subgroup $N$ and a partial integral projective resolution of length $n\ge1$,
\[
  0\longrightarrow\Pi\longrightarrow P_n\longrightarrow\cdots
  \longrightarrow P_0\longrightarrow\Z\longrightarrow0,
\]
with the $P_i$ finitely generated projective over $\Z G$, the complementary dimension is exactly
$\kappa(1-|N|^{-1})$, where $\kappa$ is the signed Euler trace of the $P_i$. In even degree or for infinite $G$, $\kappa\ge1$ (Theorem~\ref{t:trace}). The bound is sharp even for nonfree integral Euler classes (Proposition~\ref{swan}). In degree two it excludes finite normal subgroups for every finitely presented group of positive deficiency (Corollary~\ref{cor:intro}), with no residual-finiteness hypothesis.
\item \textbf{Confinement and finite-choice avoidance.} Suppose $G$ is countable, $\beta(G)>0$, $K\lhd G$ is infinite and $\beta(H)<\infty$. Then
\[
 H\text{ confined by }K
 \quad\Longleftrightarrow\quad
 [G:H]<\infty\quad\text{or}\quad H\cap R\ne1.
\]
At infinite index, Theorem~\ref{escape} supplies a finite menu of conjugators in $K$ meeting uniformly the avoidance constraints for any bounded number of previous cosets. Corollary~\ref{dichotomy} also specifies the corresponding limits in the space of subgroups. No subgroup separability is assumed; Example~\ref{nonsep} demonstrates the applicability to a nonseparable subgroup.
\item \textbf{Consequences in group theory and operator algebras.} The trace obstruction resolves the remaining finite-centre case of Murasugi's conjecture and gives the stated commensurator injectivity. Combined with known $L^2$-vanishing and $C^*$-simplicity theorems, it gives trivial amenable radical, simplicity and unique trace when positive deficiency is accompanied by $\beta(G)>0$, in particular in deficiency at least two. The intermediate-algebra consequence is an application of established commensurated-subgroup and relative averaging theorems, not a new general $C^*$-simplicity criterion.
\end{enumerate}

\subsection*{Methods and relation to prior work}
The trace argument splits off the rational trivial $N$-block but keeps track of the \emph{integral} projective class. The finite-order restriction on the Hattori--Stallings trace, a known theorem of Linnell (see \cite{BH}), identifies the complementary von Neumann trace. Periodic homology of prime-order subgroups supplies the strictness of the bound. The Swan-module example separates the Euler-trace value from the integral $K$-theory class; the underlying nonfree Swan class is classical.

The conjugation argument builds the graph of cosets whose stabilizers have infinite intersection. A hypothetical uniform finite neighborhood cover forces Bernoulli samples to be connected. Restricting cohomology to an averaged lamp then gives an exact module injection and the bound $\beta(M)\le\beta(H)/a$ at sampling density $1/a$ (Theorem~\ref{lamp}). This draws on the affiliated-operator comparison framework of Peterson--Thom \cite{PT} and the measured-relations argument of Tucker-Drob \cite{TD}. An independent measured argument proves the numerical bound. The novelty claimed here is the additional uniform sampling and finite-choice conclusion, including the exact confinement dichotomy, rather than the previously known weakly $q$-normal comparison or the general operator-algebra theorems.

Sections 2--3 give the integral trace theorem, sharpness and group-theoretic applications. Sections 4--5 treat intersection graphs, the cohomological injection and avoidance; the final example checks the absence of a separability requirement. A recent preprint of Memarzanjany~\cite{MemBeta} proposes convergence-action results under positive first $L^2$-Betti number and an FP$_2$ hypothesis; its operator-algebra corollary assumes absence of nontrivial finite normal subgroups. We neither use that proposed convergence-action theorem nor claim its general conclusions. The two main arguments are logically independent, but address complementary constraints on groups of positive deficiency or positive $L^2$-Betti number. All groups are discrete unless stated otherwise.

\section{Finite normal subgroups and the projective Euler trace}

Let $G$ be discrete and $1\ne N\lhd G$ finite of order $m$. Use right modules, with inversion to change sides. Put $e=m^{-1}\sum_{v\in N}v$, $q=1-e$. Take an exact sequence
\[
 0\longrightarrow\Pi\longrightarrow P_n\longrightarrow\cdots
 \longrightarrow P_0\longrightarrow\Z\longrightarrow0 \tag{1}
\]
with $n\ge1$ and the $P_i$ finitely generated projective over $\Z G$. No finite generation of $\Pi$ is assumed.

For $P$ represented by an idempotent matrix $A$ over $\Z G$, let $a_g=[g]\tr A$. We distinguish three quantities.
\[
 \HStr_C(P)=\sum_{g\in C}a_g,\qquad
 \tau_G(P)=a_1,\qquad
 r_\eps(P)=\rk_\Z(P\otimes_{\Z G}\Z)=\sum_C\HStr_C(P).
 \tag{2}
\]
The first is indexed by conjugacy classes. Products in reverse order are conjugate, so class sums are cyclic traces. Invariance under changing the matrix follows by extending isomorphisms between ranges to rectangular matrices using the projections. The last formula follows by applying augmentation to a split idempotent and taking ordinary rank over $\Q$. Only finite supports occur. The middle quantity is an integer directly from the entries.

On complexification $\tau_G$ is also the von Neumann dimension of the projective. In the regular representation let $E$ be the orthogonal projection onto the closed range of $A$. Idempotence gives $EA=A$, $AE=E$. Thus $\tau_G(A)=\tau_G(E)$ by cyclicity for the finite matrix trace (sum over diagonal entries, without dividing by matrix size). Faithfulness implies that a nonzero projective has strictly positive trace. This uses no comparison with $r_\eps$.

\begin{theorem}[Complementary trace gap]\label{t:trace}
Put $\kappa=\sum_{i=0}^n(-1)^{n-i}\tau_G(P_i)$. Then $(\Pi\otimes\Q)q$ is finitely generated projective over $\Q G$ and
\[
 \dim_G((\Pi\otimes\Q)q)
 =\sum_i(-1)^{n-i}\dim_G((P_i\otimes\Q)q)
 =\kappa(1-1/m). \tag{3}
\]
We have $\kappa\ge1$ if $n$ is even or $G$ is infinite. Otherwise $\kappa\ge0$ and equality is equivalent to $\Pi\cong\Z$ with trivial action.
\end{theorem}
\begin{proof}
Conjugation preserves $N$, hence $e$ is central. Projecting (1) rationally by $q$ is exact and kills $\Q$. Starting at the right, every surjection onto the previous kernel splits because the first target is projective and each new kernel is a summand. This proves the projectivity assertion and the first equality. If the rational Euler class signed from degree $n$ is $b[\Q G]$ in $K_0(\Q G)\otimes\Q$, trace gives $b=\kappa$ and the projected trace gives (3).

\emph{Arbitrary integral class.}
We include the required finite-order case of Linnell's trace restriction \cite[Theorem A]{BH}. For $C$ the class of $h\ne1$ of finite order, choose a prime $p\mid |h|$. Fix $b>0$. Expand the matrix trace of $A^{p^r}$ into closed index paths with each factor labeled by one group letter from the corresponding entry. Rotate both indices and letters. The product changes by conjugacy and the integer weight stays constant. An orbit has size $p^j$. If $j\ge b$ its contribution to $\HStr_C$ is zero modulo $p^b$. Otherwise the product is $v^{p^{r-j}}$ with $v$ a word product of length $p^j$. For fixed $b$ the set of such $v$ is finite independently of $r$. For large $r$ each power either has infinite order or has order prime to $p$. Thus none belongs to $C$. Since $A^{p^r}=A$, divisibility by every $p^b$ proves $\HStr_C(P)=0$.

Consequently, for every $z\in\CC N$ central in $\CC G$,
\[
 \tau_G(zA)=\sum_{v\in N}[v^{-1}]z\,a_v=[1]z\cdot\tau_G(A).
 \tag{4}
\]
Only complete conjugacy classes contained in $N$ enter. This proves (3) with $z=q$. It gives the same formula with factor $m^{-1}\sum_{\rho\in O}(\dim\rho)^2$ for the central block indexed by any $G$-orbit $O$ of nontrivial irreducibles of $N$, using the character formula.

\emph{Independent test of strictness by homology.}
If the trace vanishes, the projected kernel vanishes by faithfulness. Since $\Pi$ is a subgroup of a free abelian group it is free abelian and embeds in its rationalization. Thus $N$ acts trivially on $\Pi$. For $C_p\le N$, restriction of every $P_i$ is projective over $\Z C_p$, even for infinite index. Dimension shift in positive-degree homology gives
\[
 H_j(C_p;\Pi)\cong H_{j+n+1}(C_p;\Z)\qquad(j\ge1).
\]
The periodic complex for a trivial free abelian module has differentials alternately zero and multiplication by $p$. For even $n$ take $j=2$ to obtain $0=\Z/p$, impossible. For odd $n$ take $j=1$ to obtain $\Pi/p\Pi\cong\Z/p$, forcing rank one. A generator inside $(\Z G)^a$ then has finite nonempty support preserved by all translates up to sign. This forces $G$ finite. Reapply (3) with $N=G$ and the same $\kappa=0$ to get trivial action. The converse is immediate. Nonnegativity and integrality now give the stated unit gap.
\end{proof}

The argument uses no identification of the identity coefficient with the augmentation rank. Individual nonidentity coefficients need not vanish, since the Hattori--Stallings trace concerns conjugacy-class sums rather than individual coefficients.

\lead{Sharpness and failure of coefficient changes.}
For $C_m\times\Z$, tensor the cyclic resolution with maps $u-1$ and $T=\sum u^i$ with the length-one Laurent resolution with map $t-1$. The total ranks are $1,2,2,\ldots$, so $\kappa=1$ for every truncation. For finite $G$, the trace on the finite regular representation gives
\[
 |G|\kappa=\rk_{\Z}\Pi+(-1)^n .
\]
In odd length equality at zero allows the ends of (1) to be spliced, producing projective periodicity with period $n+1$ (possibly nonminimal). Odd-dimensional lens spaces of dimension at least three attain zero by orientation preservation on the sphere. Compare Swan and Adem--Hambleton \cite{AH}. Over $\Q G$ alone, $G=C_m\times\Z$, the exact sequence
\[
 0\to e\Q G\xrightarrow{\,t-1\,}e\Q G\to\Q\to0
\]
can be padded by zeros. Its rational Euler class is zero, and its complementary trace is zero even in even lengths. Here $\tau_G(e)=1/m$, $r_\eps(e)=1$ over $\Q$, and $qe=0$. Both forms of misuse are visible.

\section{Sharpness and the discrete group consequences}

We work with finitely generated projective right $\Z G$-modules in an exact sequence
\[
       0\longrightarrow \Pi\longrightarrow P_n\longrightarrow\cdots
                       \longrightarrow P_0\longrightarrow\Z\longrightarrow0 ,
\]
where finite generation and projectivity refer only to the $P_i$. Write $E_n=\sum_i(-1)^{n-i}[P_i]$ and $\kappa=\tau_G(E_n)$, where $\tau_G$ is the identity coefficient of the ordinary matrix trace of a representing idempotent. No matrix-size normalization is used.

\begin{proposition}[Sharpness with a nonfree integral Euler class]\label{swan}
For $G=Q_8\times\Z$ and $n=4j>0$ one can attain
\[
          E_n\ne[\Z G],\qquad \kappa=1,\qquad
          \dim_G((\Pi\otimes\Q)(1-e_{Q_8}))=7/8 .
\]
The difference persists under free stabilization and disappears over $\Q$. The number $7/8$ is minimal for this group, finite normal subgroup and parity.
\end{proposition}

The complementary trace lower bound follows from Theorem~\ref{t:trace}. We give the integral class calculation below.

\lead{The module and the top replacement.}
Put $A_0=\Z Q_8$, $T=\sum_{Q_8}g$ and $I=3A_0+TA_0$. The row $(3,T)$ onto $I$ splits by $w\mapsto ((1+T)w/3,-w)$, since $(1+T)T=9T$. The resulting idempotent is
\[
             \begin{pmatrix}1+T&3T\\-3&-T\end{pmatrix}
\]
with matrix trace $1$. In particular $I$ is projective.

Use the period-four resolution with ranks $1,2,2,1$ and positive multiples of four mapped by $T$ as in \cite[Section 2.1]{Hay}. There is also a geometric construction independent of the printed matrices. The free quaternion action by left multiplication on $S^3$ preserves orientation. Take a handle decomposition of the quotient with one minimum and one maximum from a Heegaard splitting. The lifted cellular complex has only bottom and top homology, both trivial copies of $\Z$. The top fundamental cycle is the sum of the translates of a top cell, with compatible orientations. Splicing by augmentation followed by this cycle gives the required period and norm map. For this construction the two middle ranks need only be equal. Left and right conventions are interchanged by group inversion, which fixes $T$.

Tensor over $\Z$ with the length-one free Laurent resolution with map $t-1$. The complexes are abelian-free and the total complex resolves $\Z$. If the periodic ranks are $a_i$ with $a_{-1}=0$, the total ranks are $a_i+a_{i-1}$. The signed sum through degree $n$ is $a_n=1$. At bidegree $(n,0)$ replace just that free summand by $I[t^{\pm1}]$ with the differential restricted along inclusion. Its only outgoing map is $T$. Its image is unchanged because $TI=3TA_0+8TA_0=TA_0$. Exactness below the top therefore survives, and the new Euler class is $[I[t^{\pm1}]]$. Its trace is one. Specialization $t=1$ preserves split projectives and detects the difference proved next. Inverting $3$ makes the ideal the whole ring.

\begin{lemma}[Stable distinction without a class-group table]
$[I]-[A_0]$ is nonzero even in reduced $K_0(A_0)$.
\end{lemma}
\begin{proof}
This is the Swan class identified by Snaith \cite[Example 5.2]{Sn}. We give a direct obstruction. Map the central involution of $Q_8$ to $+1$ and $-1$ respectively, obtaining quotient rings
\[
        A=\Z[V_4],\qquad B=\Z+\Z i+\Z j+\Z ij\subset\mathbb H .
\]
Both reduce compatibly to $C=\F_2[V_4]$. Put $S=\sum_{v\in V_4}v$. After base change to $A$ and $B$, inclusion of $I$ identifies the modules with the ideals
\[
               (3,2S)=(3-S)A,\qquad 3B .
\]
Indeed the maps are rational isomorphisms with abelian torsion-free source by projectivity. Use $(3-S)(1-S)=3$, $(3-S)(-2S)=2S$, and $S=3S-2S$. The displayed generators are bases since each is invertible rationally. In the two bases the same element $3\in I$ has coordinates $1-S$ and $1$. The transition over $C$ is therefore $u=1+S$, a unit of weight three with $u^2=1$. This computation takes place after base change on the module itself.

Equality of the two classes in reduced $K_0$ would imply equality in $K_0$ by abelian ranks. Adding a projective complement to a common stabilizing module would give $I\oplus A_0^l\simeq A_0^{l+1}$. Reducing this isomorphism through the two rings, its two matrices differ over $C$ by the transition $\operatorname{diag}(u,1,\dots,1)$, up to inversion. Thus $u$ would be a quotient of reductions of determinants, taking the determinant \emph{after} reduction to $C$.

For $A$ every unit is $\pm v$ for $v\in V_4$. Its four character values are signs, so the sum of squares of its integral coefficients is one by character orthogonality. Every reduced determinant from $A$ is thus a group element.

For $B$ localize at the prime $2$. The units are exactly the elements of odd norm, by quaternion conjugation and the inverse formula. Nonunits form the kernel of augmentation modulo two. Hence Gaussian elimination of an invertible matrix over this local ring uses row additions, permutations and diagonal units. In $C$ a unit has odd support size, and its weight modulo four is multiplicative. Indeed for a lift to $B$ the norm is a sum of four squares and equals the weight modulo four. Quaternion norm is multiplicative, and odd denominators have square one modulo four. The weight-one units are precisely the four group elements.

Apply the usual two-dimensional complex representation of quaternions to each matrix entry. The determinant of the resulting complex matrix is one for any invertible matrix over $B$. It is a Gaussian integer unit using the integral inverse, and positive real by elimination over $\mathbb H$ (a block swap has sign $+1$, and a diagonal block contributes its positive norm). In elimination over the localization the same determinant is the product of the diagonal norms. Modulo four this is the weight of the determinant over $C$, since row additions and swaps contribute one there. Thus the latter determinant has weight one as well. Its quotient with another group element cannot be $u$. This contradiction proves the lemma and finishes Proposition~\ref{swan}.
\end{proof}

\lead{Limits of the example.}
The idempotent trace alone cannot distinguish these classes. The construction does not assert that the rational Euler class is nonfree, or that this particular replacement works in all even degrees. Over $\Q[C_m\times\Z]$ alone, the two-term resolution on the trivial $C_m$-block with differential $t-1$, extended by zero, has zero complementary dimension. Over $\Z C_m$ a free action on an odd-dimensional sphere gives the zero case in odd degree. Neither contradicts the even integral bound.

\subsection{Application to positive deficiency}
Take a finite presentation of deficiency $b\ge1$. Its universal cellular chains are exact through degree one and have $\kappa=1-b$ in degree two. The group is infinite by abelianization. Theorem~\ref{t:trace} rules out every nontrivial finite normal subgroup. The $L^2$ Euler formula for this two-complex gives
\[
               \beta(G)=b-1+\dim_G\ker d_2^{(2)}
\]
because the first Betti number depends only on the fundamental group. For $b\ge2$ the group therefore satisfies the radical-free conclusion of Corollary~\ref{dichotomy} and Proposition~\ref{several}. At $b=1$ the same follows if $\beta(G)>0$. When $\beta(G)=0$ the top differential is injective on square-summable chains and hence on finite integral chains. This yields a length-two free resolution, precluding torsion by restriction to any subgroup of prime order. Thus torsion forces the positive branch. The abelian group $\Z^2$ of deficiency one shows why the distinction matters.

\begin{corollary}\label{cor:intro}
If \(G\) is finitely presented with positive deficiency then \(G\) has no nontrivial finite normal subgroup. If the kernel of \(G\to\operatorname{Comm}(G)\) is finite, it is trivial. In particular for \(\operatorname{def}(G)\ge2\), both \(G\to\operatorname{Comm}(G)\) and \(\operatorname{Aut}(G)\to\operatorname{Comm}(G)\) are injective.
\end{corollary}
\begin{proof}
The first assertion was just proved. The kernel of the natural commensurator map is normal, and is finite in deficiency at least two by Hillman's Theorem~14 \cite{HillmanComm}. If an automorphism \(\alpha\) agrees with the identity on a finite-index subgroup, take its normal core \(L\). For every \(g\), the element \(g\alpha(g)^{-1}\) centralizes \(L\), hence lies in the kernel of the commensurator map. As that kernel is trivial, \(\alpha\) is the identity. 
\end{proof}

\begin{corollary}\label{cor:radical}
If \(G\) is finitely presented with positive deficiency and \(\beta(G)>0\), then \(G\) has trivial amenable radical, \(C_r^*(G)\) is simple, and its canonical trace is the unique tracial state. In particular these conclusions hold in deficiency at least two, and such groups have trivial centre. In deficiency one with \(\beta(G)=0\), every deficiency-one presentation complex is aspherical and \(G\) is torsion-free.
\end{corollary}
\begin{proof}
An infinite amenable normal subgroup forces \(\beta(G)=0\) by Cheeger--Gromov vanishing. The remaining possibility of a nontrivial finite amenable radical is excluded by Corollary~\ref{cor:intro}. Trivial amenable radical gives uniqueness of the canonical trace by Breuillard--Kalantar--Kennedy--Ozawa \cite[Theorem 1.3]{BK}. For simplicity, use their Theorem 1.5 in the positive-\(L^2\)-Betti-number case. The deficiency inequality and the asphericity assertion for the zero-Betti-number case follow from the cellular \(L^2\) Euler identity just established. More explicitly, vanishing of the reduced \(L^2\) top kernel forces the integral cellular \(\pi_2\) to vanish, so the simply connected universal cover of the two-complex is contractible. A finite-dimensional free resolution precludes torsion.
\end{proof}

\begin{corollary}[Intermediate reduced group algebras]\label{cor:intermediate}
Suppose $G$ satisfies the hypotheses of Corollary~\ref{cor:radical} with $\beta(G)>0$. Every intermediate $C^*$-algebra
\[
 C_r^*(G)\subseteq A\subseteq C_r^*(\operatorname{Comm}(G))
\]
is simple and has a unique tracial state, the restriction of the canonical trace. In particular this holds in deficiency at least two and for intermediate algebras inside $C_r^*(\operatorname{Aut}(G))$.
\end{corollary}
\begin{proof}
A $C^*$-simple group is icc, so its natural inclusion into the abstract commensurator is injective. Li--Scarparo \cite[Corollary 3.14 and Theorem 3.5]{LiScarparo} show that this commensurated inclusion is $C^*$-irreducible and that the extended action of the commensurator on the Furstenberg boundary of $G$ is free. The $G$-action is strongly proximal; hence each probability measure on that boundary is moved by a net in $G$ towards a point mass at a point free for the commensurator. Relative Powers averaging, by R\o rdam \cite[Theorem 5.3]{Rordam}, gives for every $x\in C_r^*(\operatorname{Comm}(G))$ and every $\epsilon>0$ an average of conjugates by unitaries from $G$ within $\epsilon$ in norm of $\tau(x)1$. Any tracial state on $A$ is invariant under these conjugations, so agrees with $\tau$ on $A$. Simplicity follows from the $C^*$-irreducible inclusion. The automorphism group embeds into the abstract commensurator, as an automorphism acting trivially on a finite-index subgroup of an icc group is trivial.
\end{proof}

\begin{corollary}[The centre conjecture of Murasugi]\label{cor:murasugi}
If \(G\) is finitely presented with deficiency at least two, its centre is trivial. If \(G\) has deficiency one and is nonabelian, its centre is trivial or infinite cyclic.
\end{corollary}
\begin{proof}
The first assertion follows from Corollary~\ref{cor:radical}. For the second, any nonidentity finite-order central element would generate a forbidden finite normal subgroup. Hence any nontrivial centre contains an infinite-order element. The deficiency-one, nonabelian case of the corollary to Hillman's Theorem~1 \cite[Section 3, p.~468]{HillmanCentre} then gives infinite cyclic centre. Thus the remaining finite-order possibility in Murasugi's conjecture \cite{Murasugi} is excluded by the trace bound.
\end{proof}

\section{Conjugates with small intersections}

All groups here are countable and discrete. Write $R=\radam(G)$ for the amenable radical of the ambient group. Define $\Gamma(L,H)$ on $L/H$ by joining distinct cosets $uH,vH$ if
\[
             |uHu^{-1}\cap vHv^{-1}|=\infty .
\]
Write $N[D]$ for a set of vertices $D$ together with all its neighbors. Thus a vertex outside $N[D]$ is new even for finite $H$. For $K\lhd G$ let $L=KH$, so $L/H$ is the $K$-orbit of $H$. Stabilizers in this graph always mean the full conjugates of $H$ in $L$.

\begin{theorem}[Finite choices for simultaneous avoidance]\label{escape}
Suppose $\beta(G)>0$, $K\lhd G$ is infinite, $[G:H]=\infty$ and $\beta(H)<\infty$. Put $R=\radam(G)$. Then $R$ is finite and $L/H$ is infinite. For each $d\ge0$ and finite $E\subset G\setminus R$, there is a finite $P\subset K$ such that for every $D\subset L/H$ with $|D|\le d$, some $k\in P$ satisfies
\[
              kH\notin N[D],\qquad kHk^{-1}\cap E=\varnothing .
\]
The choices may even be required to satisfy $k(H\cap R)k^{-1}=H\cap R$.
\end{theorem}

\begin{corollary}[Exact scope of the index statement]\label{dichotomy}
For $\beta(G)>0$, infinite normal $K$ and $\beta(H)<\infty$,
\[
 H\text{ is confined by }K
 \quad\Longleftrightarrow\quad [G:H]<\infty\ \text{ or }\ H\cap R\ne1.
\]
At infinite index there are distinct cosets $k_iH$ with pairwise finite stabilizer intersections and $k_iHk_i^{-1}\to H\cap R$ in the space of subgroups. At infinite index, the members of the $K$-orbit closure contained in $R$ are exactly the $K$-conjugates of $H\cap R$.
\end{corollary}
\begin{proof}
Exhaust $G\setminus R$ by increasing finite sets. At step $i$ use Theorem~\ref{escape} with all previously chosen vertices. Membership of every fixed group element eventually agrees with membership in $H\cap R$. Restriction to the finite $R$ is continuous with finite image. Conversely, conjugating the convergent sequence by any fixed element of $K$ realizes the corresponding conjugate of $H\cap R$. This proves the orbit assertion. If $H\cap R\ne1$, use $R\setminus\{1\}$ as witness. If the index is finite, the core of $H$ is infinite and any one of its nonidentity elements suffices. The sequence rules out all other cases.
\end{proof}

In the radical-free case this is an exact finite-index dichotomy. If $R=1$ and $\beta(G)<\infty$, a confined $H$ has finite $\beta$ exactly at finite index, with $\beta(H)=[G:H]\beta(G)$. Finite generation suffices for finite $\beta$, by bounding the first chain rank. If $\beta(G)=\infty$, even $H=G$ has infinite $\beta$.

\begin{lemma}[Sampling with a uniform finite bound]\label{sample}
Let $\Gamma$ be a connected countably infinite vertex-transitive graph. Suppose there is an integer $b$ such that each finite vertex set $F$ is contained in $N[D_F]$ for some at most $b$ vertices, which can depend on $F$. Retain each vertex independently with probability $0<p\le1$. Almost surely the induced graph is nonempty and connected.
\end{lemma}
\begin{proof}
Only $p<1$ needs proof. Nonemptiness follows by independence. Bernoulli sampling is ergodic for a transitive action here. Indeed, products of the centered, variance-one coordinate functions over finite sets form an orthonormal basis, by density of cylinders. Every nonempty finite set has infinite orbit, since the union of its translates is the whole vertex set. Thus an invariant square-summable coefficient family vanishes away from the empty set.

For an increasing finite exhaustion $F_n$, the event that at most $b$ open components meet $F_n$ has probability at least $p^b$. It suffices to open all of $D_{F_n}$, since every open vertex in $F_n$ then lies in the component of one of these centers. The events decrease, so with probability at least $p^b$ the total number of components is at most $b$. Connectivity of a pair is a countable union over finite paths. Hence the component count is measurable and, by ergodicity, is a fixed finite integer $c\ge1$ almost surely.

If $c>1$, some fixed pair belongs to different open components with positive probability. Force open the vertices of a fixed finite path between them. This merges at least two components and creates none, since the new vertices connect to the endpoints. The resulting law is absolutely continuous with respect to the original product law, a contradiction. This is the finite insertion argument of Newman--Schulman \cite{NS}, applied to all components. Local finiteness plays no role.
\end{proof}

A finite clique cover gives such a bound by taking one vertex per nonempty clique, even a fixed dominating set. The converse fails for the countable complete bipartite graph with two infinite parts. Dependence matters. Keeping just one random part of that graph gives marginal $1/2$ and a disconnected sample.

\section{Why sampling divides the Betti number}
\begin{theorem}[Restriction to one lamp]\label{lamp}
Let $M$ be countable and $Y=M/H$ infinite. Fix $a\ge2$. If the induced graph on independent samples of density $1/a$ in $\Gamma(M,H)$ is almost surely connected, then
\[
                             \beta(M)\le\beta(H)/a .
\]
In fact the cohomological map below has zero kernel as a module.
\end{theorem}
\begin{proof}
Let $W=(\bigoplus_Y C_a)\rtimes M$, with $M$ permuting the coordinates. Set $B=L(W)$ and $U=\Aff(W)$, the affiliated ring. Cocycles use the left action of the group, and cohomology carries the commuting right $U$-action. Dimensions of right modules are taken over the opposite ring with the same trace.

\emph{Ambient dimension.} For every subgroup $D\le W$ one has
\[
                          \dim_B H^1(D,U)=\beta(D).
\]
Here are details behind Peterson--Thom \cite[Lemma 2.1 and Remark 2.3]{PT}. For a free left $\CC D$-resolution $P_*$ of $\CC$, induction $L(D)\to B$ is flat and dimension preserving \cite[Theorem 1.18]{Luck}. The same holds for the Ore localization $B\to U$ \cite[Section 2]{PT}. Thus $H_1(U\otimes_{\CC D}P_*)$ has dimension $\beta(D)$. Adjunction identifies the cochain complex with the $U$-dual of this induced complex. Left self-injectivity of $U$ makes duality exact, and the dimension of the dual equals that of the original module \cite[Corollary 3.4]{Thom}. The involution interchanges the two self-injectivity conventions. No tensor product has been moved through an infinite product of cochains.

\emph{The target.} Let $e_y$ be the average of the lamp group at $y$, and $e=e_H$. These commuting projections have the joint distribution of independent indicators of mean $1/a$. Indeed, Fourier transform of the direct sum gives the product of uniform dual groups, and $e_y$ selects the trivial character at $y$. We have $g e_y g^{-1}=e_{gy}$ for $g\in M$. In particular $e$ commutes with $H$. Define
\[
 \rho:H^1(M,U)\longrightarrow H^1(H,eU),\qquad
                         [b]\longmapsto[e\,b|_H].
\]
This is right $U$-linear. The target is naturally $H^1(C_a(H)\times H,U)$, where $C_a(H)$ denotes the lamp at the base coset. To see this, average the values of a cocycle on the finite factor to obtain $v$. Subtract the coboundary $g\mapsto v-gv$ to kill the factor. Commutativity of the two factors puts the remaining values in $eU$. Extension by zero on the finite factor is inverse on classes, since a coboundary zero there is implemented in $eU$. Finite-index scaling gives target dimension $\beta(H)/a$.

\emph{Edge identity.} If $[b]\in\ker\rho$, subtract a coboundary implemented by an element of $eU$ to arrange $e b(h)=0$ for $h\in H$. Use $b(gh)=b(g)+gb(h)$. For $s\in H\cap gHg^{-1}$ compare $b(sg)$ with $b(g(g^{-1}sg))$. Multiplication on the left by $e e_{gH}$ kills the two terms involving $H$ and gives
\[
                        (1-s)e e_{gH} b(g)=0 .
\]
An element $x\in U$ invariant on the left under an infinite subgroup vanishes. Indeed $x\,1_{[0,n]}(|x|)$ is bounded with range in the invariant vectors of $\ell^2(W)$, which vanish on each infinite orbit. The cuts exhaust the domain in graph norm. The same argument shows that if $p_i x=0$ for projections with join $p$, then $px=0$. Translating the preceding identity by $u$ with $g=u^{-1}v$ now gives
\[
           e_{uH}e_{vH}\bigl(b(u)-b(v)\bigr)=0                         \tag{5}
\]
for adjacent vertices. Normalization gives it also for equal cosets with different representatives.

\emph{From edges to all pairs.} Multiply along any finite path by the product of its vertex projections and telescope (5). For a fixed pair the join of these path products equals the product of the two endpoint projections. Both events agree almost surely by the hypothesis, and the trace on the abelian von Neumann algebra is faithful. The cut argument proves (5) for every pair.

\emph{Gluing in the correct module.} Enumerate the cosets by $u_iH$. The projections
\[
                   q_i=e_{u_iH}\prod_{j<i}(1-e_{u_jH})
\]
are orthogonal and have join $1$ by almost sure nonemptiness. On the algebraic direct sum of left ideals define
\[
              \bigoplus_i Uq_i\longrightarrow U,\qquad
             \sum_i x_i q_i\longmapsto\sum_i x_i q_i b(u_i).
\]
It is well-defined by right multiplication by each $q_i$ to recover the input summands. Extend it by left self-injectivity to a left module endomorphism of $U$, necessarily right multiplication by some $T$. Thus $q_i T=q_i b(u_i)$. Equation (5) implies $q_i e_{uH}(T-b(u))=0$ for all $i,u$, hence $e_{uH}T=e_{uH}b(u)$. Apply this at $gu$ and at $u$ to get
\[
                e_{guH}(T-b(g)-gT)=0 .
\]
Joining over $u$ proves $b(g)=T-gT$. This is actual injectivity. Monotonicity of dimension gives the inequality.
\end{proof}

\lead{Independent comparison by measured relations.}
For the inequality one can avoid the affiliated gluing step entirely. We adapt Tucker-Drob \cite[Theorem 3.1, Lemma 3.2(i) and Section 3.C]{TD}. Color $M/H$ independently with $a$ equiprobable colors and multiply this shift by an ordinary Bernoulli shift of $M$ with nonatomic base. The action is free almost everywhere and ergodic. For ergodicity use the finite-support orthonormal basis argument on the disjoint union of the coordinate sets $M/H$ and $M$, both with infinite orbits. Write $\mathcal R_M,\mathcal R_H$ for the orbit relations. Partition by the color at $H$ into $H$-invariant pieces $A_i$. Put
\[
                  \mathcal S=\bigsqcup_i\mathcal R_M|_{A_i}.
\]
Each piece meets almost every orbit, so this relation has index $a$. The subgroup $H$ is infinite since otherwise the graph would be edgeless. Put $Q(H)=\{g:|H\cap gHg^{-1}|=\infty\}$. By the cited lemma $\mathcal R_H$ is $q$-normal in the subrelation generated within the pieces by $Q(H)$-moves.

That subrelation equals $\mathcal S$. Indeed if $x,gx\in A_i$, the vertices $H,g^{-1}H$ have color $i$ at $x$. Take a monochromatic path $u_j H$ from $H$ to $g^{-1}H$, with representatives starting at $1$ and ending at $g^{-1}$. Then $u_j^{-1}x$ stay in $A_i$, and successive moves $u_{j+1}^{-1}u_j$ belong to $Q(H)$. Equal cosets use a move in $H$. Countability allows one common conull set. The relation inequality and the index and free-action formulas used in \cite[Section 3.C]{TD} give
\[
              a\beta(M)=\beta(\mathcal S)\le\beta(\mathcal R_H)=\beta(H).
\]
This check shares the measured Betti-number theory of Peterson--Thom. The new input in this use of Tucker-Drob is induced connectivity for a particular random partition.

\section{From a witness to a graph, and beyond}
\begin{lemma}[A bound impossible at infinite index]\label{unbound}
Under the assumptions of Theorem~\ref{escape}, $[L:H]=\infty$. For every $b$ there is a finite subset of $L/H$ which no $b$ closed neighborhoods cover. This remains true for finite subsets chosen in $K_0H/H$ if $K_0$ has finite index in $K$, still allowing centers in all of $L/H$.
\end{lemma}
\begin{proof}
If $[K:K\cap H]<\infty$, each pair of conjugates of $H$ contains in its intersection a finite-index subgroup of $K$ by normality. So $\Gamma(G,H)$ is complete on an infinite set. Theorem~\ref{lamp} for arbitrarily large $a$ contradicts $\beta(G)>0$. Thus $L/H$ is infinite.

The subgroup $L$ contains the infinite normal $K$, so it is $s$-normal and $\beta(L)\ge\beta(G)$ by \cite[Theorem 5.6]{PT}. Suppose some $b$ works for all finite subsets. The graph has at most $b$ components by testing one vertex per component. The stabilizer $M$ in $L$ of the component of $H$ has finite index, contains $H$ and acts transitively on that component. Indeed any element sending $H$ into it preserves it. The component is infinite and is $\Gamma(M,H)$. Centers outside it do not help. Lemma~\ref{sample} and Theorem~\ref{lamp} would force $\beta(M)=0$, contradicting finite-index scaling. Finally, if a uniform bound worked on the $K_0$-orbit, finitely many translates would give one on the $K$-orbit.
\end{proof}

\begin{lemma}[The finite lists]\label{list}
With $\beta(G)>0$, the amenable radical $R$ is finite. If $K_0$ is infinite normal and $E\subset G\setminus R$ is finite, then for any $\epsilon>0$ there is a nonempty list $s_1,\ldots,s_m$ in $K_0$ such that every amenable $U\le G$ satisfies
\[
       m^{-1}\#\{j:s_jUs_j^{-1}\cap E\ne\varnothing\}<\epsilon .
\]
\end{lemma}
\begin{proof}
Cheeger--Gromov vanishing \cite[Ch.~7 of the book]{Luck} excludes an infinite amenable normal subgroup. The quotient $\bar G=G/R$ has trivial amenable radical and $\beta(\bar G)=|R|\beta(G)>0$. For the finite-kernel formula, the central average over $R$ cuts out a corner isomorphic to $L(\bar G)$ with trace multiplied by $1/|R|$. Inflate a free $\CC\bar G$-resolution to $G$. It is projective, since the regular quotient module is the summand given by this average. Taking homology gives the formula.

Breuillard--Kalantar--Kennedy--Ozawa \cite[Theorem 1.5]{BK} gives $C^*$-simplicity of $\bar G$. Its infinite normal subgroup $\bar K_0$ has trivial centralizer. Indeed the intersection with its centralizer is abelian normal. If the centralizer were nontrivial it would be infinite, and their product would be an infinite normal direct product of two infinite groups. Its $\beta$ is zero by the product formula, contradicting \cite[Theorem 5.6]{PT}. Thus $\bar K_0$ is plump by Ursu \cite[Theorem 1.3]{Ursu}.

For $E\ne\varnothing$, lift a common averaging list so that
\[
 \left\|m^{-1}\sum_j \lambda_{\bar G}(\bar s_j^{-1}\bar f\bar s_j)\right\|
                           <\epsilon/|E|\quad(f\in E).
\]
The indicator of the amenable image $\bar U$ defines a state on the reduced algebra. Indeed unit vectors on normalized finite F{\o}lner sets inside $\bar U$ have diagonal coefficients tending to this indicator. Evaluation and a union bound give the result, since a hit upstairs gives a hit downstairs. For empty $E$ use the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{escape}]
Take $K_0=K\cap C_G(R)$, infinite normal of finite index in $K$. Use Lemma~\ref{list} with $\epsilon=1/2$. For $y\in K_0H/H$ write $U_y=\St_L(y)$. Call $y$ bad if every $s_j y$ has stabilizer hitting $E$. At a bad vertex select one element of $s_j^{-1}Es_j\cap U_y$ for each $j$. The group generated by this tuple cannot be amenable by the lemma. Thus vertices with the same tuple form a clique, since their stabilizers contain a common infinite subgroup. There are at most $|E|^m$ tuples. Take a set $B$ of one representative per nonempty clique, so the bad set lies in $N[B]$.

Use Lemma~\ref{unbound} to find a finite set $F\subset K_0H/H$ which cannot be covered by $|B|+md$ closed neighborhoods. For any proposed $D$ there is a vertex
\[
                  y\in F\setminus N\bigl[B\cup\textstyle\bigcup_j s_j^{-1}D\bigr].
\]
Some $s_jy$ avoids $E$, and it lies outside $N[D]$. Choose once and for all $k_y\in K_0$ representing each $y\in F$. Take $P=\{s_j k_y:j\le m,\ y\in F\}$. Centralization gives the last assertion.
\end{proof}

\lead{The confinement implication.} In the radical-free case, a confining witness $E$ makes \emph{every} vertex bad, using $K_0=K$. The tuples then give a finite clique cover. A common single hit could have finite order. It is the entire tuple and the uniform bound for amenable subgroups that prevent this failure. Only the level-zero list is used.

\subsection*{One conjugator for several subgroups}
Here is an additional consequence when conjugation is by the whole group. It requires a different order of translation from Lemma~\ref{unbound}.

\begin{proposition}\label{several}
Suppose $\beta(G)>0$. Given finitely many $H_i$ of infinite index with finite $\beta(H_i)$, finite sets $D_i\subset G/H_i$ and a finite $E\subset G\setminus R$, there is a single $g\in G$ such that $gH_i\notin N[D_i]$ and $gH_i g^{-1}\cap E=\varnothing$ for all $i$.
\end{proposition}
\begin{proof}
First fix one $H=H_i$ and write $Q=\{g:gH\in N[\{H\}]\}$. We claim that no finite $F\subset G$ has the property
\[
       \text{for every finite }W\subset G\text{ some }x\in G
                       \text{ satisfies }Wx\subset FQ.                 \tag{6}
\]
Finite $H$ gives finite $Q$, so take $H$ infinite. Write $D=FH/H$. Property (6), applied with inverses, says that for every finite $W$ there is a vertex $v$ whose closed neighborhood hits every $wD$, $w\in W$. The finite sets of components meeting $wD$ have the finite intersection property. One component therefore meets all translates, and by transitivity so does every component. In particular there are only finitely many, all infinite.

For each component $C$ take a finite connected set containing $D\cap C$. Within this set identify vertices with commensurable stabilizers, keeping one representative per class, to form $B_C$. Such vertices have identical closed neighborhoods, since finite-index restriction preserves infinitude of intersections. Thus $B_C$ is connected and any neighborhood hitting $D\cap C$ hits $B_C$. Choose a vertex $b$ of $B_C$ maximal for the preorder $U\preceq V$ if $[U:U\cap V]<\infty$ on its stabilizers. Then $\St(b)$ has infinite orbit on each remaining vertex. Otherwise maximality would imply commensurability. Infinitely many translates of $B_C$ by $\St(b)$ can be made disjoint off $b$. At each step the forbidden motions form a finite union of cosets of infinite-index subgroups of $\St(b)$, so use B.~H. Neumann's coset covering lemma \cite{Neu}. Conditional on $b$ being open, independent trials now put it in a fully open translate almost surely, also when the block is a singleton. By transitivity of the component stabilizer and countability, every open vertex of $C$ is so covered almost surely.

For independent sampling at $p=1/a$ and finite $W$, open the single witness $v$ above, an event of probability $p$. In its component $C$ all fully open sets $wB_{w^{-1}C}$ with $w\in W$ are then in one open component, since each meets $N[\{v\}]$ and is connected. Formally require any two such fully open blocks to be connected. The event that \emph{some} $C$ satisfies this condition decreases as $W$ exhausts $G$. Its limiting probability is at least $p$. Finiteness of the component set implies that some fixed $C$ satisfies the condition for all $w$ with positive probability. The coverage just proved, using even the translates preserving $C$, makes its sample connected with positive probability, hence almost surely by ergodicity. Transitivity gives this for the component of $H$. Repeat for each $a$ and apply Theorem~\ref{lamp} to its finite-index stabilizer, a contradiction. This proves the claim.

Next, $G$ cannot be a finite union of sets $F_iQ_i$ of this kind. Otherwise color $t$ by an index $c(t)=i$ covering it. Take a minimal nonempty compact invariant subset of the orbit closure for $(g\cdot c)(t)=c(tg)$, and a point $z$ in it with $z(1)=i$. Existence follows by compactness and nested intersections. By minimality every orbit in this subset meets that cylinder. A finite set $A$ of coordinates thus detects color $i$ at every point. For finite $W$, apply this to $w\cdot z$ and approximate $z$ on $AW$ by $x\cdot c$. Then $Wx\subset A^{-1}F_iQ_i$, contradicting the claim. This proves simultaneous neighborhood avoidance, since the preimage of $N[D_i]$ is a finite union of translates of $Q_i$.

Finally, for $r\ge1$ subgroups use Lemma~\ref{list} with $K_0=G$ and $\epsilon=1/r$. For each $i$, vertices with hits at at least $m/r$ indices are covered by finitely many cliques. Record those indices and a hit at each, and use the same amenability contradiction as above. Simultaneously avoid neighborhoods of all their representatives and all $s_j^{-1}D_i$. For the chosen vertex tuple, fewer than $m$ indices hit anything in total. Left multiplication by a remaining $s_j$ gives the required $g$.
\end{proof}

\begin{example}[A nonseparable nonamenable test]\label{nonsep}
Let $G=\langle a,t,z\mid ta^2t^{-1}=a^3\rangle=BS(2,3)*\langle z\rangle$ and $H=\langle a^2,z\rangle$. The presentation has deficiency two. Corollary~\ref{cor:radical} and the Euler identity give $\beta(G)>0$ and $R=1$. The affine action with $a(x)=x+1$, $t(x)=3x/2$ shows that $a$ has infinite order. Free product normal forms give $H\cong F_2$, $a\notin H$, and distinct cosets $(az)^nH$ for $n\ge0$. In any finite quotient the order $h$ of $a$ satisfies $\gcd(h,2)=\gcd(h,3)$, so $h$ is odd and the image of $a$ belongs to the image of $H$. Thus $H$ is nonseparable and $\beta(H)=1$. Theorem~\ref{escape} applies even with conjugators constrained to any infinite normal subgroup of $G$.
\end{example}

\section*{AI use and provenance}
The author formulated the research questions, directed the investigation, and selected the scope and presentation of the manuscript. OpenAI GPT-6.3 Astra was used in the AI-assisted research and drafting workflow, and GPT-6.2 Astra was used in separately configured AI-assisted audit sessions, according to the author's account of the models used. The arguments were also subjected to additional internal adversarial AI reviews; no specific model is attributed to those additional reviews. These checks do not constitute independent human peer review. The author is responsible for the manuscript and its mathematical claims.


\begin{thebibliography}{99}
\bibitem{AH} A. Adem and I. Hambleton. Minimal Euler characteristics for even-dimensional manifolds with finite fundamental group. \emph{Forum Math. Sigma} 11 (2023), e24. Remarks 1.2, 2.8, 3.4. \doi{10.1017/fms.2023.18}.
\bibitem{BH} A. J. Berrick and L. Hesselholt. Topological Hochschild homology and the Bass trace conjecture. \arx{1305.6438}. See also P. A. Linnell, Decomposition of augmentation ideals and relation modules, \emph{Proc. London Math. Soc.} 47 (1983), 83--127, Lemma 4.1.
\bibitem{BK} E. Breuillard, M. Kalantar, M. Kennedy and N. Ozawa. $C^*$-simplicity and the unique trace property for discrete groups. \emph{Publ. Math. IHES} 126 (2017), 35--71. \doi{10.1007/s10240-017-0091-2}.
\bibitem{Hay} T. Hayami. On Hochschild cohomology ring of the integral group ring of the quaternion group. \emph{Tsukuba J. Math.} 29 (2005), 363--387. \doi{10.21099/tkbjm/1496164962}.
\bibitem{HillmanCentre} J. A. Hillman, Aspherical four-manifolds and the centres of two-knot groups, \emph{Comment. Math. Helv.} 56 (1981), 465--473.
\bibitem{HillmanComm} J. A. Hillman, Deficiency and commensurators, \emph{J. Group Theory} (2018), \doi{10.1515/jgth-2017-0050}. Theorem 14 and the question following it.
\bibitem{HillmanSchmidt} J. A. Hillman and A. Schmidt, Pro-\(p\) groups of positive deficiency, \emph{Bull. Lond. Math. Soc.} 40 (2008), 1065--1069. \arx{0802.3825}.
\bibitem{LiScarparo} K. Li and E. Scarparo. $C^*$-irreducibility of commensurated subgroups. \arx{2210.00827}, Corollary 3.14 and Theorem 3.5.
\bibitem{Rordam} M. R\o rdam. Irreducible inclusions of simple $C^*$-algebras. \arx{2105.11899}, Theorem 5.3.
\bibitem{Luck} W. L\"uck. $L^2$-invariants from the algebraic point of view. \arx{math/0310489}. See also \emph{$L^2$-Invariants}, Springer, 2002, Chapters 1, 6 and 7, for product, dimension and vanishing theorems.
\bibitem{MemBeta} F. Memarzanjany, Positive first $L^2$-Betti number and convergence actions, HexagonMath 2701.02045v1 (2027).
\bibitem{Murasugi} K. Murasugi, On the center of the group of a link, \emph{Proc. Amer. Math. Soc.} 16 (1965), 1052--1057. \doi{10.1090/S0002-9939-1965-0185000-0}.
\bibitem{NS} C. M. Newman and L. S. Schulman. Number and density of percolating clusters. \emph{J. Phys. A} 14 (1981). \doi{10.1088/0305-4470/14/7/028}.
\bibitem{Neu} B. H. Neumann. Groups covered by permutable subsets. \emph{J. London Math. Soc.} 29 (1954), 236--248, Lemma 4.1.
\bibitem{PT} J. Peterson and A. Thom. Group cocycles and the ring of affiliated operators. \emph{Invent. Math.} 185 (2011), 561--592. \arx{0708.4327}.
\bibitem{Sn} V. Snaith. Restricted determinantal homomorphisms and locally free class groups. \emph{Canad. J. Math.} 42 (1990), 646--658. \doi{10.4153/CJM-1990-034-7}.
\bibitem{TD} R. Tucker-Drob. Invariant means and the structure of inner amenable groups. \arx{1407.7474}.
\bibitem{Thom} A. Thom. $L^2$-cohomology for von Neumann algebras. \arx{math/0601447}.
\bibitem{Ursu} D. Ursu. Relative $C^*$-simplicity and characterizations for normal subgroups. \arx{1910.13495}.
\end{thebibliography}
\end{document}